\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage[cmex10]{amsmath}
\usepackage{amssymb,amsthm,booktabs}
\DeclareFontFamily{OMX}{fixedex}{}
\DeclareFontShape{OMX}{fixedex}{m}{n}{<->cmex10}{}
\SetSymbolFont{largesymbols}{normal}{OMX}{fixedex}{m}{n}
\DeclareMathSizes{10}{10}{8}{6}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\xor}{\mathbin{\oplus}}

\newcommand{\mc}{\mathrm{MCSP}}

\makeatletter
\def\ps@sparse{\def\@oddhead{\small\textsc{Sparse MCSP and Gap-MCSP}\hfil\textit{Circuit complexity}\hfil\thepage}\let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{plain}
\noindent{\small\scshape Computational complexity\hfill\textup{MSC 2020\enspace 68Q17}}
\par\noindent\rule{\linewidth}{0.6pt}
\begin{center}
{\huge\bfseries Circuit lower bounds for sparse MCSP\\[4pt]
and Gap-MCSP in the full binary basis\par}
\vspace{12pt}
{\large Daniele Cappello\par}
\vspace{3pt}
{\small UNICO research project\par}
\end{center}

\begin{abstract}
Let $N=2^m$. For every fixed rational $\lambda<1943/910$ and integer
$k\ge2$, we prove that more than $\lambda N$ gates are necessary to
separate truth tables of circuit size at most $S$ from those of size
greater than $T$ whenever $m-1\le S\le T$ and
$T2^{\lfloor m/k\rfloor}\le N$, for all sufficiently large $m$.
Both the deterministic separator and the circuits represented by the
tables may use all binary Boolean operations with unrestricted reuse.
In particular, the bound exceeds $2.135N$ for exact MCSP in this range.
For an inner De Morgan basis the result holds starting at $4(m-1)$.
The proof changes coordinates at parity gates with a single-use input
and bounds the cost of the new coordinates by affine covers. We give
a finite certificate for the cover inequality and identify the main
statements verified in Lean.
\end{abstract}

\section{Statement and strategy}

How many gates does it take to recognize the truth tables of small
circuits? We study the Minimum Circuit Size Problem (MCSP) and its
promise version, Gap-MCSP. The two circuit sizes play different roles.
The \emph{inner} size measures the cost of generating a table. We bound
the size of an \emph{outer} circuit that reads the entire table as input.

All logarithms are binary unless specified otherwise. A full-basis
circuit is a list of gates. Each applies any truth table of two bits to
two primary inputs or earlier results, allowing repetition. It costs
one per gate. Inputs and fan-out are free. The output selects a wire.
For the outer circuit only, a final complement is free. An inner constant
or negation costs one gate. Number the addresses of $\F^m$ by any
bijection and put $N=2^m$. Let $Y_s$ consist of the $N$-bit words
obtainable in that order as truth tables of inner circuits with at most
$s$ gates. A separator has acceptance set $A$ satisfying
$Y_S\subseteq A\subseteq Y_T$. Thus $S=T$ gives exact $\mc$.

\begin{theorem}\label{main}
Fix $p,q\in\mathbb N$, $q>0$, $910p<1943q$, and $k\ge 2$ integral.
There is an $m_0$ depending only on these parameters such that for every
$m\ge m_0$, every enumeration and every pair of integer thresholds
\[
 m-1\le S\le T,\qquad T2^{\lfloor m/k\rfloor}\le 2^m,
\]
every full-basis separator of size $s$ satisfies $pN<qs$.
For inner De Morgan circuits (binary AND and OR, unary NOT and constants,
all charged), replace $m-1$ by $4(m-1)$ while keeping the outer basis.
\end{theorem}

For example, $s>2.135N$ follows by taking $p=427,q=200$.
We do not include the limiting rational in the strict inequality.
The range contains $S=T=m-1$ for $k=2$ and large $m$. Both answers
occur there by the counting estimate below. An exact separator always
exists by truth-table synthesis.

\paragraph{Relation to previous work.}
We use the full binary model and the restriction strategy of
Thistlethwaite~\cite[Definitions 2.1--2.2 and Sections 3--7]{th}.
For deterministic exact MCSP, his Theorem~1.1 gives every fixed
rational coefficient below $2+(\log_2 7-2)/14$ when the lower
threshold is $\lceil m^{5/3}\rceil$, with the same upper endpoint
as above. His Section~7 also gives a threshold $C_\lambda m^{8/5}$.
Section~9 explains how the construction of Brehm, Ishai and
Resch~\cite[Theorem 21]{bir} gives a linear cutoff with a
slope-dependent constant. That argument leaves $S=m$ out of reach.
Our list construction in Section~2 directly attains $m-1$ for the
full inner basis. Thistlethwaite's Theorem~1.2 treats the promise pair
$T=2^{\lfloor\beta m\rfloor}$ and $S=\lfloor T/(cm)\rfloor$
for fixed rational $0<\beta<1$ and fixed integer $c\ge1$.
Our theorem increases the limiting coefficient in this comparison
and allows the two thresholds to vary independently subject to the
displayed conditions. We only claim the deterministic result.
The bounds of Artsemyeu~\cite{art}, Cappello~\cite{cap} and
Pei~\cite{pei} concern De Morgan separators.
Pei~\cite{share} also studies the number of distinct reused gates.
Here we count excess operand positions.

\paragraph{Strategy.}
Call an input \emph{private} if it is read only once.
At a varying parity gate we can replace such an input by the output
of the gate without changing the number of accepted assignments.
Some new coordinates then have uncontrolled statistics.
We account for these coordinates explicitly and recover part of their
cost when they feed fixed parities. The other main ingredient is a
family of compulsory inputs cheap enough to survive a sequence of
restrictions even at inner size $m-1$.

\section{A small list of compulsory inputs}

Assume $m\ge2$. Choose fixed positive integers
\[
 B\ge 10^7,\quad 910pB+1935q<1943qB,\quad M\ge292B,\quad
 D=8BM,\quad b=4B,\quad J=8b .
\]
This is possible since $1943q-910p>0$. Set $\rho=1/M$. A mask fixes
some coordinates to prescribed bits and leaves the rest untouched.
Let $\mathcal U_j$ consist of a base list (including the two constant
words) overlaid with up to $j$ masks from a second list, in order, with
repetition. Use lists with multiplicity throughout. We first work with
the full inner basis. The last paragraph of the proof of
Theorem~\ref{main} handles the cost of negations in the De Morgan basis.

\begin{lemma}\label{menu}
For all sufficiently large $m$ there exist lists with the following
properties.
\begin{enumerate}
\item All entries of $\mathcal U_{3D}$ have inner size at most $m-1$.
Its length is bounded by a polynomial $L$ in $m$ depending on the fixed parameters.
\item On a nonempty designated sample in the base list, every pattern
on $j\le J$ distinct coordinates occurs and has probability at most $2^{1-j}$.
\item Under a uniform list mask each coordinate is fixed with probability
in $[\rho-\rho^2,\rho+\rho^2]$, to each particular value with probability
at least $\rho/2-\rho^2$. Two distinct coordinates are both fixed with
probability at most $2\rho^2$.
\end{enumerate}
These pattern and mask bounds survive projection onto any subset.
\end{lemma}
\begin{proof}
Put $R=3D+1$. Choose a constant $a$ large enough that
$J^2(R+1)2^{-a}<2^{-2J-2}$ and $(R+1)2^{-a}<\rho^2/2$.
There are $2^a$ indices. Allocate disjoint blocks of $r$ address columns
to all sequences of indices of length at most $R$, where $r$ is a
constant specified below. An index omits every block whose sequence
contains it. Each column is omitted by at most $R$ indices and any
nonempty list of at most $R$ indices omits a common block. Extra columns
are not omitted.

Draw an index uniformly and project the address to $a$ linear forms
with zero coefficients on omitted columns and independent uniform
coefficients elsewhere. For two distinct addresses, a distinguishing
column is omitted with probability at most $R2^{-a}$. Otherwise
the random distinguishing column makes the difference of the two
images uniform, giving collision probability $2^{-a}$. Use a uniform Boolean table
on the image for a base word, or independent uniform symbols from
$2M$ choices per image for a mask, two symbols fixing zero and one
respectively. A union bound gives the base pattern probability between
$2^{-j}-2^{-2J-2}$ and $2^{-j}+2^{-2J-2}$.
The mask single-position probabilities are exact. The joint fixing
probability is at most $3\rho^2/2$.

For clarity, we give a short existence argument for thinning these
distributions. There are $O_J(N^J)$ tests of patterns or mask events.
Independent empirical means of $C m$ draws for each list have variance
at most $1/(4Cm)$, but we need simultaneous control. For an indicator
$U$, the second derivative of $\log_e\E e^{t(U-\E U)}$ is a tilted
Bernoulli variance at most $1/4$. Integration twice, multiplication
over independent draws and Markov's inequality at $t=\pm4\eps$ bound
the two-sided failure probability by $2\exp(-2Cm\eps^2)$.
Take fixed $\eps<\min(2^{-2J-2},\rho^2/2)$ and large enough $C$.
The union bound is less than one. Add the two constant bases
\emph{after} designating this sample.
Then $L=(\lceil Cm\rceil+2)(\lceil Cm\rceil+1)^{3D}$ suffices.

Every overlay depends on at most $u=Ra$ parities with a common block
omitted. Group the remaining columns by their $u$-bit coefficient
vectors. Computing one parity per group uses at most $m-r$ gates and
one common zero. Combining them to obtain the $u$ forms and evaluating
an arbitrary function of the forms by binary selection costs at most
$u(2^u+1)+4\cdot2^u$ more gates. Take
$r=2+u(2^u+1)+4\cdot2^u$. All blocks fit for large $m$.
A constant base can be assigned any index. Projection preserves the
estimates by restriction of tests.
\end{proof}

Take $d=m+1$ and $H=(T+1)(2d+5)$. A full-basis table of size at
most $T$ is specified by $T$ padded records (a flag, two $d$-bit
addresses and four operation bits) and a selector. Thus $|Y_T|\le2^H$.
This also bounds every projection of $Y_T$. Uniformly for the stated
range, for large $m$,
\begin{equation}\label{room}
 2^{3D}B(2+H+8LH)\le N.
\end{equation}
Indeed $H=O((m+1)T)$ and $2^{\lfloor m/k\rfloor}$ dominates any fixed
polynomial in $m$. In what follows a stage retains $w\ge N/2^{3D}$ raw
inputs. Its menu is the projection of $\mathcal U_j$ for some $j$,
and its catalog is the same projection of $Y_T$. Write $l$ for menu
length and $e=\lfloor w/B\rfloor$. In particular
\[
 2+H+8lH\le e,\qquad 2H+1<w.
\]

\section{Minimal networks and local credits}

At each stage choose a circuit accepting its menu and accepting only
words in its catalog, minimizing lexicographically the number $s$ of
gates, the number of gates varying on the menu, the number of internal
operand pins and finally the sum of the indices feeding the pins (raw
inputs numbered zero, gates from one). Only stages for which such a
circuit exists are used. The output is nonconstant by sparsity and is
not a literal since the constant words are both accepted. Trimming and
absorbing unary functions or constants into their consumers show that
every gate is live and depends on two different wires. A binary operation
essential in both inputs is a signed AND or parity. A parity means XOR
up to a constant. A wire is fixed if constant on the menu. A raw input
is private if it occurs just once. Let $K$ count uses of gate outputs
beyond the first, counting both operand positions and the final selector.
Then the number $P$ of raw pins satisfies
\begin{equation}\label{pins}
 P+K=s+1 .
\end{equation}

\begin{lemma}\label{min}
A gate with a fixed operand is fixed. If a fixed parity $g=r\xor S_0\xor c$
reads a raw input $r$ and a computed wire $S_0$, and $g$ is not the final
gate, the only reader of $S_0$ is $g$. No gate reads both a raw input
$r$ and the output of a gate reading $r$.
\end{lemma}
\begin{proof}
For the first assertion substitute the fixed bit in that gate, absorb
the resulting unary operation, and append an AND enforcing the claimed
value on the original operand. The operand precedes the removed gate,
so the test is valid. Every newly accepted word was previously accepted,
and all menu words are retained. Removing a varying gate in this way
would save size or lower the second criterion.

For the second assertion suppose a different gate uses $S_0$.
Replace one such use by the signed $r$ determined by the prescribed
value of $g$. This leaves $S_0$ and $g$ unchanged (the changed reader is downstream of $S_0$) and saves one
internal pin. It preserves all signals whenever $g$ has its prescribed
value. Bypass one reader of $g$ by substituting its prescribed bit
and append the check of $g$ to the output. The bypassed reader was
fixed by the first assertion. The new check is fixed. Even if this is
the very reader just edited, the bypass consumes at least the pin from
$g$, does not increase the charge of any downstream pin and the new
gate requires at most two internal pins. More precisely, if the
other input of the bypassed gate was internal, two internal pins
disappear. If it was raw, at least one downstream occurrence of
the bypassed output becomes raw (or the final output to be checked
is itself raw, saving one check pin). A constant bypass can be
represented as a constant unary function of a raw input.
Thus size drops or the number of internal pins strictly drops without
increasing the preceding criteria. Finally, a reader of $r$ and $g(r,z)$
can use $r,z$ directly with a changed binary table. This preserves all
outputs and decreases the pin count or the last criterion.
\end{proof}

We give the local counting argument in detail because we will also
apply it to a circuit which is no longer minimal. Suppose the circuit
is live and accepts its nonempty menu. All raw inputs vary on the menu.
The final gate has the fixed value selected for acceptance.
Every gate depends essentially on both operands and each varying gate
has two varying operands. The circuit has $w$ raw inputs, $s_0$ gates, distinct
operands at each gate and at most $2^H$ accepted words.

Use variables for the inputs and gates. Pin each fixed gate to its
value by a two-position relation on two copies of that variable.
In each gate equation substitute fixed variables, retaining the
remaining variables in input--input--output order. With fewer than
two remaining positions the equation is automatic, since the menu
exhibits both values of any varying variable. The resulting relations
have arity two or three. Their total number $P_c$ of positions is at
most $3s_0+1$. Each fixed gate costs one net extra position before
deducting all its uses as an operand, and only the output may have
none. Satisfaction implies actual evaluation in gate order and hence
acceptance, so there are at most $2^H$ satisfying assignments.

A variable with total degree one can either solve its relation for
arbitrary other values, or can be flipped at some menu assignment
in one of the first two positions. Indeed an output is solvable,
as is an input of an essential parity. At a signed AND the opposite
varying input can be put at its disabling value on the menu. The
duplicated pin relation cannot have a degree-one variable. These
alternatives still hold after deleting relations. At any stage call
a relation removable if some degree-one variable solves it. Call a
variable credited if incident to a ternary relation and either of
degree one or of degree two with its second incidence in a removable
binary relation.

\begin{lemma}\label{credit}
The number $C_*$ of credited variables satisfies
$2w+C_*\le s_0+1+4lH$. Also at most $2lH$ variables can be
covered by groups defined as follows. At each of the $l$ menu assignments
and each of the first two positions, take all variables occurring
only at that position and individually flippable there in every
incident relation. Include unused variables in every group.
\end{lemma}
\begin{proof}
Changes in one group can be made simultaneously since no relation sees two
of them. Each group has size at most $H$. For the first bound, charge
$4l$ for an unused variable, three for a credited variable and two
otherwise. The sum is at most $P_c+4lH$, as we now show by induction
on the number of relations with the variable set unchanged.

If nothing is removable, take the degree plus twice the number of
group memberships. This pays for every variable. One of degree one
is in a group, one of degree two is not credited, and an isolated
variable is in all groups. Otherwise delete a removable binary
relation if possible, else a removable ternary relation. The residual
solution count is at most $2^{H+1}$. Store the old bit and repair the
solving variable. No charge decreases. In the binary case an affected
credited variable retains its ternary incidence and becomes degree
one. Removability in untouched relations persists. In the ternary
case there were no removable binary relations, so affected credits
become isolated. The solving variable itself had charge at most the
removed arity $a$ and gains at least $4l-a$. Apply induction with
$H+1$ and $P_c-a$, then subtract the gain. This proves the claimed
sum bound. Its left side is at least $2(w+s_0)+C_*$.
\end{proof}

\section{Pivoting private inputs}

In the minimum circuit let $F,A$ count parity gates with respectively
two and zero raw operands, let $u=s-F$, and write $R_s$ for the
number of raw pins at nonlinear gates. If there are $h_0$ nonlinear
gates, then $w\le H+h_0+1$. Indeed start at an accepted point and
maintain an affine flat through it on which all processed signals are
affine. For a nonlinear gate fix one input by at most one equation.
Finally fix the output. The resulting flat is accepted.
Counting the contributions of each gate to $u+A+h_0+P=2s+R_s$
and using~\eqref{pins} yields
\begin{equation}\label{first}
 u+w+A\le s+K+R_s+H .
\end{equation}

Let $T_c$ count private raw inputs read by a fixed parity. There cannot
be two raw operands in such a parity by Lemma~\ref{menu}. Nor can it
be the output, since varying its private input reverses the answer on every
assignment of the other bits, contradicting $w-1>H$. Its computed
operand varies on the menu and has this parity as sole reader by
Lemma~\ref{min}.

\begin{lemma}\label{closed}
If $T_c>e$ there is a projection deleting $v=\min(T_c,\lfloor w/2\rfloor)$
inputs and yielding an admissible circuit of size at most $s-5v/2$.
\end{lemma}
\begin{proof}
Select $v$ such terminals, meaning fixed parities, together with their
computed operands. These $2v$ gates are distinct by exclusivity and
variation. Substitute the terminal constants and delete the pairs.
No removed signal is an operand of a selected source gate. The
terminals are fixed, and each source has a unique reader. The
private inputs occur nowhere else. The terminal readers are fixed
and distinct from all deleted gates. There are at least $v/2$ of
them. Each has become unary or constant and can be absorbed in its
consumers. Any accepted residual word lifts by first
evaluating the source operands with substituted terminals, and then
choosing each private bit to make its terminal correct. Evaluation
in gate order verifies this lift. A constant accepting output is thus
impossible since the reduced width exceeds $H$. On menu words the constants were
correct to begin with. Thus the projected menu is accepted within the
projected catalog, proving the claim.
\end{proof}

Now suppose $T_c\le e$. For every varying parity reading a private
input, choose one such input as its \emph{pivot}. Let $f$ count the
chosen direct (two raw inputs) parities, $\ell$ the mixed ones and
$V=f+\ell$. Replace the value of each pivot coordinate by that
parity's value, keeping all other coordinates. This map is injective. Equal images force equal gate outputs in topological order, since
a chosen gate has its value recorded and no other gate reads its
pivot directly. The second operand of each chosen gate is then
known, so the parity equation recovers the pivot. Finiteness gives bijectivity.

Remove the chosen gates, feed their consumers from these new
coordinates and prune $d_0$ dead gates. The output gate remains,
being fixed. The resulting network $C'$ has $s'=s-V-d_0$ gates,
$K'$ excess uses and at most $2^H$ accepted assignments. Its
surviving traces agree on corresponding words. All new coordinates
vary, no two operands of a surviving gate merge, and a varying gate
still has varying operands. The $f$ direct coordinates pull back to
affine functions on two old inputs. We call the $\ell$ mixed ones
\emph{opaque}. We assume no frequency law for them.

Write $W$ for nonpivot coordinates of degree one in $C'$, $U$ for
pivots of degree one whose reader is not a fixed parity, $R_f,R_\ell$
for all live pin counts of direct and mixed pivots, $R=R_f+R_\ell$,
and $Y$ for pivot pins at parity gates. Use primes for $u,A$ in $C'$.

\begin{lemma}\label{ledger}
The two networks satisfy
\begin{align}
 K+2w &\le s+V+T_c+1+6lH, \label{la}\\
 V+d_0+W+U+2w &\le s+3+6lH+H, \label{lb}\\
 K'+R+2w+d_0 &\le s+V+W+1+4lH, \label{lc}\\
 K'+R &\le K+f+d_0, \label{ld}\\
 u'+A'+Y+\ell &\le u+A . \label{le}
\end{align}
\end{lemma}
\begin{proof}
For~\eqref{la}, count two pins per raw input. Unused inputs and
private inputs at nonlinear gates belong to the groups of
Lemma~\ref{credit}. Indeed a varying opposite operand takes a
disabling value. A fixed opposite operand either disables the gate
or would make the output vary, contrary to Lemma~\ref{min}. The loss
here is at most $4lH$. Missing pins at parities cost at most $T_c+V$,
except for unchosen private partners of direct pivots. These partners
are unused in $C'$, costing at most $2lH$. Apply~\eqref{pins}.

For~\eqref{lb}, apply Lemma~\ref{credit} to $C'$ with the transported
menu, which need not contain the two constant words but still varies
on every raw input. Consider the $W+U$ private inputs. If the reader
varies, the input receives a credit for its ternary relation. If it is
nonlinear and fixed, the input belongs to a group as above.
The remaining case is a nonpivot $t$ at a fixed parity $g$.
Exclude at most two inputs read by the output gate. Originally $g$
read $t$ and a computed operand $S_0$, since two raw inputs display
all four patterns. Its only reader for $S_0$ was $g$ by
Lemma~\ref{min}, regardless of the old degree of $t$. If $S_0$ is
still computed, it has a ternary defining relation and one incidence
in the parity constraint solvable through $t$. Transfer its credit
to $t$. These transferred credits are distinct and never use a raw
credit. If $S_0$ became a pivot, this pivot also has just this reader.
Flipping both bits preserves the circuit. The pairs are disjoint, so
there are at most $H$ such $t$. Thus $W+U\le C_*+2lH+H+2$.
Substitute the credit bound and $s'=s-V-d_0$.

For~\eqref{lc}, the $w-V$ nonpivots have at least
$2(w-V)-W-4lH$ pins since at most $2lH$ inputs are unused. Add $R$
and use $P'=s'+1-K'$. For~\eqref{ld}, among $s+K-1$ old internal pins
are the $s'+K'-1$ surviving internal pins, $R$ converted pins and at
least $\ell$ internal pins entering removed mixed gates. For~\eqref{le}
a nonlinear gate contributes one to $u+A$, a parity contributes two
minus the number of its raw pins. Each converted pin at a surviving
parity saves one, and each deleted mixed parity saves one.
\end{proof}

\section{An affine covering inequality}

An affine flat is a nonempty translate of a binary vector subspace.
For a set of formal bit strings, a cover is a collection of contained
flats with nonnegative weights whose sum at each point is at least one.
Its cost is the sum of weight times $z^{\dim D'}$ over its flats $D'$.
Use
\[
 z=2^{-8/200},\quad \nu=2^{77/200},\quad
 \sigma=2^{85/200},\quad c=1/\nu,\quad r=1/\sigma=zc .
\]
For a signed AND/XOR formula on $t$ distinct formal leaf occurrences
let $a$ count XOR nodes having two internal children.

\begin{lemma}\label{profile}
Each output fiber has a cover of cost at most $\nu^t\sigma^a$,
and the graph, including an output bit, has one of cost at most
$\nu^{t+1}\sigma^a$.
\end{lemma}
\begin{proof}
Normalize the three costs by those respective bounds. A literal
has normalized costs $(c,c,zc^2)$. Negation exchanges the fibers.
Products multiply costs, unions admit the sum, free bits cost $z$
each and affine isomorphisms preserve cost. One affine equation
costs a factor at most $1/z$ by intersecting each flat, discarding
empty intersections. Consider children of sizes $i\le j$ with
normalized bounds $(a_0,a_1,f)$ and $(b_0,b_1,g)$.
For AND, upper bounds in order zero, one, graph are
\[
 r^j a_0+r^i b_0,\qquad a_1 b_1,\qquad
 \min\{c r^j a_0+a_1g,\ c r^i b_0+b_1 f\}.
\]
Indeed, for the zero fiber use the union of the two zero cylinders. For the graph
split according to one child, using a fixed output when it is zero.
An unused child's extra factor $\sigma^{-a_{\rm child}}$ is at most one.

When the first child is a literal, use instead $r b_0+c r^j p_1$
for the zero fiber, where $p_1$ is the uniform probability that the
second child is one. On the literal-one slice take each zero flat of
the second child and extend it to the other slice by every translation,
splitting its weight uniformly. Each extension is affine and gains
one dimension. At each point of the literal-zero slice the resulting
weight is at least $1-p_1$, by averaging the old covering inequality.
Add that entire slice at weight $p_1$.

For XOR with a literal the bounds are $(g,g,rg)$ by identifying a
fiber with the other graph and the graph with that graph times a
free bit. For $i,j\ge2$ they are
\[
 \min\{\nu fg,r(a_0b_0+a_1b_1)\},\quad
 \min\{\nu fg,r(a_0b_1+a_1b_0)\},\quad zfg .
\]
Indeed the graph of the sum is the affine image of the product of
graphs, injective there, and a fiber can be cut out by one equation
on the two child output bits before projecting onto the leaves,
or covered by two products of fibers.

Here is the finite induction certificate. Appendix~\ref{table} lists
states $(i,x,y,h,u)$. The first entry is leaf count capped at seven,
the next three are upper bounds in thousandths, and $u/16$ is the
exact one-density for $i<5$ and one otherwise. Use the capped sizes
in decreasing powers of $r$ only. The true sizes remain in the
normalizations. The following finite checks use the upper bounds
\[
 (c,r,z,\nu)\ \le\ (7658,7449,9727,13059)/10000
\]
componentwise (raise both sides to power 200). For a complemented
state of size at least five keep $u=16$, an upper bound on the density. For AND with a literal use
the translated bound, not the general cylinder sum. The entire
test, with rational arithmetic, is as follows.
\begin{quote}\small\upshape
For each state require all three costs in [0,1].\\
Require (1,766,766,571,8).\\
For each state require a dominating complemented state.\\
For every ordered pair of states, sort by capped size.\\
Check both AND and XOR as follows.\\
\hspace*{1em}Set size to the capped sum. If size is below 5, use\\
\hspace*{1em}density $pq$ or $p+q-2pq$ for child densities $p,q$.\\
\hspace*{1em}Otherwise set density to 1. Compute the three bounds.\\
\hspace*{1em}Require a state at this size and density dominating\\
\hspace*{1em}all three bounds simultaneously.
\end{quote}
The table has $1,3,7,17,13,15,25$ rows by size. The checks succeed
for the 81 complements and all $2\cdot81^2$ binary tests. All
operations on the bounds are monotone in the quantities rounded
upwards. This proves the assertion by induction, including arbitrary
signs. An unused leaf can be left free in the cover. Constant
subformulas simplify to constants or signed projections and do not
increase the bound.
\end{proof}

\section{Certificates at dependent occurrences}

We spell out the passage from a formula on distinct occurrences to
a network on actual inputs. For a live signed network, cut repeated
uses by expanding one occurrence of each gate, following the output
backwards in reverse topological order. Every gate has at least one
occurrence available when processed. Replace each other occurrence
by a reference and mark its producer once. Mark the output too. With
$K'$ excess uses there are $K'$ references and at most $K'+1$ marks.
Variable slots can carry affine labels on the new coordinates.
Constants and references have slot weight zero.

Cut a subtree whenever the sum of open variable slots reaches $b$,
close it, and replace its root by a reference. There are at most
$k_0=\lfloor(s+1)/b\rfloor$ such cuts since at least $b$ previously
uncharged slots close each time and at most $s+1$ exist. Each of the
at most $k_0+1$ pieces has at most $2b-2$ slots. A local record
specifies reference values and required marked values, adding two
ends per cut. If $r_i$ counts its bits, then
\begin{equation}\label{records}
 \sum_i(r_i+1)\le 2K'+3k_0+2 .
\end{equation}
For fixed record bits substitute references by constants. At each
marked gate impose its output value as a formula constraint and
use that constant further up. The resulting constraints use disjoint
formal occurrences, and their product cover has the bound in
Lemma~\ref{profile}. Inconsistent records can be discarded. An XOR
with two internal children in a simplified formula can only come from
one with two computed operands in the original network.

Let $t_i$ count variable slots and $a_i$ the charged internal XORs.
Assume that, apart from $o_i$ exceptional slots, their pulled-back
values on the old cube are affine in at most four old bits each.
They are all affine in the \emph{new} cube, whose coordinate change
is bijective. For a sample point $x$ use its true local record and
denote by $e_i(x)$ the least codimension of an affine flat through
the transformed point satisfying this record. We claim
\begin{equation}\label{mgf}
 \E_{\rm sample}\, 2^{208 e_i(x)/200}
   \le 2^{1+o_i+r_i}\sigma^{t_i+a_i}.
\end{equation}

To see this, fix a record and a flat of dimension $d'$ in its
formal satisfying set. A nonempty inverse image under the affine
occurrence map on the new cube has codimension $j\le t_i-d'$.
Under the uniform law on the old cube it has probability $2^{-j}$
by bijectivity. The probability under the base sample is at most
$2^{1+o_i}2^{-j}$. Indeed intersect the formal flat with the affine image of all
realizable label vectors before projecting onto the good labels.
Every retained good value then has at least one realizable extension
inside the flat. Under the uniform law, conditional on that good value,
all realizable extensions are equally likely by affinity, and there
are at most $2^{o_i}$ of them. Thus the projected event has probability
at most $2^{o_i}2^{-j}$. For the remaining event
use Lemma~\ref{menu} on the at most $4(2b-2)\le J$ old input bits.
Do not condition the sample on the record. Points of the flat using
the chosen record have $e_i\le j$. Their moment contribution is at
most $2^{1+o_i}2^{8j/200}\le2^{1+o_i}z^{d'-t_i}$.
Sum first against cover weights and then over all records, using
$\nu/z=\sigma$. This proves~\eqref{mgf}.

For each anchor, intersect the minimizing flats in the new cube.
They contain the anchor and preserve every recorded signal. In gate
order a referenced producer already has its recorded value, and
within each expanded subtree the equations reproduce the marked
outputs. Equivalently, evaluating the pieces with the record gives
a consistent gate assignment, unique by acyclicity. No acyclicity
of the graph of pieces is required. Hence every point of the
intersection is accepted. If the network accepts at most $2^{H'}$
points, summing codimensions gives $\sum_i e_i(x)\ge w-H'$.
Taking logarithms of~\eqref{mgf} and using Jensen's inequality and
\eqref{records}, with $t=\sum_i t_i$, $a=\sum_i a_i$, $o=\sum_i o_i$,
yields
\begin{equation}\label{certificate}
 208w\le208H'+85(t+a)+200(2K'+3k_0+2+o).
\end{equation}

\section{Opaque coordinates and the gate bound}

For every fixed parity of $C'$ that reads a private opaque coordinate,
choose one such coordinate. Let $g$ count these gates, called guards.
Replace each guard by its prescribed constant on the menu, retaining
its operand positions in the graph. The transformed sample is still
accepted. The enlarged acceptance set has size at most $2^{H+g}$. To see this,
evaluate the modified circuit, then repair each chosen private
coordinate using the other operand, sign and required constant.
No such coordinate is read elsewhere. In gate order this preserves
the modified signals in the original network $C'$. Saving the $g$
old coordinate bits makes this repair injective.

For any remaining raw--raw parity compress both operands into a
single affine label and a zero constant. At a guard use an absorbing
constant in place of its selected raw pin, with a signed AND to
produce the prescribed value. If both pins were raw both may be
constants. In particular a guard that originally read two raw pins
saves one slot even relative to their compressed representation.
Labels involving a mixed pivot are exceptional. All other labels
depend on at most four old bits. By~\eqref{pins} in $C'$ and the
compression, the parameters in~\eqref{certificate} satisfy
\[
 t\le u'+1-K'-g,\qquad a\le A',\qquad o\le R_\ell-g.
\]
There are no new XOR nodes. The endpoint count is unchanged and
$t\le s+1$. Taking $H'=H+g$ proves
\begin{equation}\label{saved}
 208w+77g\le208H+85(u'+1+A')+315K'+200R_\ell+600k_0+400 .
\end{equation}
The guard saves $85+200-208=77$.

Charging each pivot separately gives
\begin{align}
 315V+315f\le{}&
 315R_f+85\ell+115R_\ell+85Y+77g \notag\\
 &+230f+115U+800lH . \label{rebate}
\end{align}
A direct pivot demands 630. Two uses suffice, and one gives 315
plus 230, with a further 85 for a parity reader or 115 from $U$.
A mixed pivot demands 315. Two uses give $85+230$. One gives
$85+115$, plus 115 from $U$ unless the reader is a fixed parity.
Then $Y$ gives 85 and the remaining 30 is charged to its guard,
which pays for at most two such pivots. Unused pivots have deficit
at most 400 each and number at most $2lH$ by Lemma~\ref{credit}.

Combining~\eqref{first}, \eqref{le}, \eqref{saved} and~\eqref{rebate}
gives
\begin{align*}
 293w+315V+85f \le{}&
 85s+85K+85R_s+293H+315(K'+R)\\
 &+115U+800lH+600k_0+485 .
\end{align*}

Suppose $R_s\le2K+e$. Bound $315(K'+R)$ by adding 230 copies
of~\eqref{lc} and 85 copies of~\eqref{ld}, after rearrangement.
The $85f$ terms cancel, giving
\begin{align*}
 753w+85V+145d_0\le{}&
 315s+340K+230W+115U\\
 &+293H+1720lH+600k_0+715+85e.
\end{align*}
Insert~\eqref{la}, move $85V$ to the right, and use
$255V+230W+115U\le255(V+d_0+W+U)$ and~\eqref{lb}. Hence
\begin{align*}
 1943w &\le910s+340T_c+548H+5290lH+600k_0+1820+85e\\
       &\le910s+1935e \qquad\text{if }s\le(p/q)w .
\end{align*}
Indeed $k_0\le e$ since $s\le3w$ and $b=4B$, and
$548H+5290lH+1820\le910(2+H+8lH)\le910e$.
This contradicts the choice of $B$. We have proved
\begin{equation}\label{abundant}
 s\le(p/q)w,\quad T_c\le e\quad\Longrightarrow\quad R_s>2K+e .
\end{equation}

\section{The restriction step}

We return to the original minimum circuit at the current stage.
For a raw input $r$ and bit $v$, group the nonlinear gates reading
$r$ which are forced to constants by $r=v$. The group contains no
internal edges by Lemma~\ref{min}. The number of distinct readers,
including the final selector, is at least the number of group gates.
Otherwise delete the group and simulate its outputs separately at
each reader. For one affected operand restore its producer at the
reader. For two, the answer is constant at $r=v$, and a binary
function of the two remaining signals at $r\ne v$. Use one gate
for that function and another for switching between it and the
constant. Thus the increase per reader is at most one gate, also
for a final selector. This simulation in topological order strictly
saves gates if readers are fewer.

Count at each gate one event per group for which it is a reader,
namely that $r$ is fixed to $v$. There are at least $R_s-2$ events because each
nonlinear raw pin has one forcing value and the final selector
contributes to at most two groups. Add the event of fixing each
direct raw pin of the gate. There are at most four events per gate.
By Lemma~\ref{min} no raw pin at a reader is also the raw coordinate
of a forcing event there. Same-coordinate events of opposite signs
are incompatible. Equal signed events were counted only once.

Let $Z$ count gates hit by at least one event under a random list
mask and let $J'$ count fixed raw coordinates. Each hit makes the
gate unary or constant, so all hits can be suppressed in gate order.
When~\eqref{abundant} applies, Lemma~\ref{menu} and the two-term
inclusion--exclusion bound give
\[
 \E Z\ge(\rho-\rho^2)P+(\rho/2-\rho^2)(R_s-2)-12\rho^2s,
 \qquad \E J'\le(\rho+\rho^2)w .
\]
Indeed there are at most six pairs per gate. By~\eqref{pins}, the
coefficient of $\rho$ in the first lower bound is
$s+(R_s-2K)/2$. Since $R_s-2K\ge e+1>w/B$, $s\le3w$, $P\le4w$
and $R_s\le6w$,
\[
 \E[Z-(s/w)J']\ge \rho w/(2B)-49\rho^2w .
\]
The probability of fixing more than half the coordinates is at most
$8\rho^2$ by applying the pair bound to $J'(J'-1)$ and using
$\lfloor w/2\rfloor(\lfloor w/2\rfloor+1)\ge w(w-1)/4$ on that event.
Replacing the gain there by zero loses at most $24\rho^2w$.
Since $M\ge292B$, the resulting mean is greater than $w/D$.
Thus there is a mask with $w'=w-J'\ge w/2$ and residual gate count
$s'\le s-Z$ satisfying
\[
 \frac{s'}{w'}\le\frac{s}{w}-\frac1D .
\]
Every accepted residual input lifts using the mask. Conversely any
projected word at menu depth $j-1$ lifts to an accepted word by
applying this mask last at depth $j$. A constant accepting answer
is impossible since $w'>H$. Constant propagation therefore requires
no extra output gate.

\begin{proof}[Proof of Theorem~\ref{main}]
First take the full inner basis. If the bound fails, start with
$\mathcal U_{3D}$ and the catalog $Y_T$, and at every step minimize
again. While $j>0$, either use the preceding mask or apply
Lemma~\ref{closed}. In the latter case the ratio drops by at least
$(5/2-p/q)v/(w-v)>1/D$, since $v>w/B$ and $p/q<1943/910$.
The terminal projection preserves the entire projected menu, so we
can drop one level. Both moves keep at least half the coordinates.
Equation~\eqref{room} supplies all the needed slack. After $3D$ steps
the ratio would be at most $p/q-3<0$, a contradiction.

For a De Morgan inner circuit, every gate can be simulated by a full
binary gate using a repeated input if necessary. Conversely every
binary gate is a constant, a signed projection, a parity up to a sign,
or a signed AND. A signed AND needs at most two input negations, an
AND and an output negation. XOR can use $(x\lor y)\land\neg(x\land y)$.
XNOR uses $(x\land y)\lor\neg(x\lor y)$. Thus each needs at most four
charged gates. A separator for the De Morgan inner convention accepts
all full-basis tables of cost at most $\lfloor S/4\rfloor$ and accepts
only full-basis tables of cost at most $T$. Apply the full-basis case.
\end{proof}

\section{Verification and attribution}
We checked the theorem statements locally in Lean 4.37.0. In the namespace
\texttt{Svolta.V2}, the entries \texttt{asymptotic\_gap}, \texttt{asymptotic\_exact},
\texttt{demorgan\_gap} and \texttt{demorgan\_exact} use $k=b'+1$.
The theorem \texttt{beyond} specializes the first assertion to
$427/200$. The finite proof is in \texttt{V2Proof}. The modules
\texttt{V2Chart}, \texttt{V2Budget}, \texttt{V2Estimate} and
\texttt{V2Ratio} treat the pivot changes, the two accounts and their
combination. \texttt{V2Validation} exposes the model and signatures.
The formal proof uses a rational dual estimate on flat weights
instead of extracting fractional covers, and finite averaging instead
of the exponential tail argument of Lemma~\ref{menu}. The formal derivation
establishes the stated bounds. The alternative arguments in this text
require their own mathematical assessment.

\paragraph{Contributions and methods.}
Daniele Cappello directed the research programme, set its goals and
coordinated the comparisons and checks. OpenAI Codex was used to develop
the mathematical arguments, produce and check the Lean proofs, search
the literature and draft the manuscript.
The text is primarily AI-generated. The computational checks described
here do not constitute independent human peer review.

\clearpage
\appendix
\section{Induction certificate for Lemma~\ref{profile}}\label{table}
Read each of the three panels from top to bottom. Coordinates $x,y,h$
are in units of $1/1000$. The coordinate $u$ is in units of $1/16$.
The capped size is $i$. There is no upper limit on the actual size
represented by the rows with $i=7$.
\begin{center}
\small\setlength{\tabcolsep}{3.6pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular}{rrrrr@{\qquad}rrrrr@{\qquad}rrrrr}
\toprule
$i$ & $x$ & $y$ & $h$ & $u$ & $i$ & $x$ & $y$ & $h$ & $u$ & $i$ & $x$ & $y$ & $h$ & $u$\\
\midrule
1 & 766 & 766 & 571 & 8 & 4 & 950 & 345 & 878 & 1 & 6 & 892 & 892 & 665 & 16 \\
2 & 571 & 571 & 426 & 8 & 5 & 386 & 774 & 755 & 16 & 6 & 920 & 766 & 706 & 16 \\
2 & 587 & 856 & 875 & 12 & 5 & 444 & 718 & 755 & 16 & 7 & 8 & 999 & 977 & 16 \\
2 & 856 & 587 & 875 & 4 & 5 & 562 & 663 & 892 & 16 & 7 & 30 & 999 & 975 & 16 \\
3 & 438 & 638 & 652 & 12 & 5 & 607 & 648 & 892 & 16 & 7 & 117 & 999 & 964 & 16 \\
3 & 450 & 744 & 824 & 14 & 5 & 616 & 706 & 752 & 16 & 7 & 459 & 999 & 920 & 16 \\
3 & 638 & 438 & 652 & 4 & 5 & 622 & 677 & 749 & 16 & 7 & 684 & 901 & 824 & 16 \\
3 & 656 & 756 & 824 & 10 & 5 & 648 & 607 & 892 & 16 & 7 & 712 & 717 & 971 & 16 \\
3 & 744 & 450 & 824 & 2 & 5 & 663 & 562 & 892 & 16 & 7 & 717 & 712 & 971 & 16 \\
3 & 756 & 656 & 824 & 6 & 5 & 677 & 622 & 749 & 16 & 7 & 736 & 769 & 894 & 16 \\
3 & 875 & 875 & 652 & 8 & 5 & 706 & 616 & 752 & 16 & 7 & 737 & 738 & 944 & 16 \\
4 & 336 & 555 & 615 & 14 & 5 & 718 & 444 & 755 & 16 & 7 & 738 & 737 & 944 & 16 \\
4 & 336 & 792 & 614 & 14 & 5 & 774 & 386 & 755 & 16 & 7 & 761 & 761 & 918 & 16 \\
4 & 345 & 950 & 878 & 15 & 5 & 999 & 999 & 745 & 16 & 7 & 769 & 736 & 894 & 16 \\
4 & 503 & 801 & 878 & 13 & 6 & 373 & 814 & 890 & 16 & 7 & 786 & 786 & 893 & 16 \\
4 & 555 & 336 & 615 & 2 & 6 & 460 & 686 & 890 & 16 & 7 & 811 & 811 & 868 & 16 \\
4 & 580 & 687 & 806 & 11 & 6 & 543 & 628 & 919 & 16 & 7 & 837 & 837 & 844 & 16 \\
4 & 652 & 733 & 999 & 9 & 6 & 559 & 588 & 882 & 16 & 7 & 864 & 864 & 821 & 16 \\
4 & 671 & 811 & 742 & 12 & 6 & 588 & 559 & 882 & 16 & 7 & 892 & 892 & 798 & 16 \\
4 & 687 & 580 & 806 & 5 & 6 & 628 & 543 & 919 & 16 & 7 & 901 & 684 & 824 & 16 \\
4 & 733 & 652 & 999 & 7 & 6 & 686 & 460 & 890 & 16 & 7 & 921 & 921 & 776 & 16 \\
4 & 749 & 803 & 745 & 10 & 6 & 724 & 766 & 848 & 16 & 7 & 951 & 951 & 755 & 16 \\
4 & 792 & 336 & 614 & 2 & 6 & 737 & 753 & 851 & 16 & 7 & 982 & 982 & 734 & 16 \\
4 & 801 & 503 & 878 & 3 & 6 & 753 & 737 & 851 & 16 & 7 & 999 & 8 & 977 & 16 \\
4 & 803 & 749 & 745 & 6 & 6 & 766 & 724 & 848 & 16 & 7 & 999 & 30 & 975 & 16 \\
4 & 811 & 671 & 742 & 4 & 6 & 766 & 920 & 706 & 16 & 7 & 999 & 117 & 964 & 16 \\
4 & 824 & 824 & 614 & 8 & 6 & 814 & 373 & 890 & 16 & 7 & 999 & 459 & 920 & 16 \\
\bottomrule
\end{tabular}
\end{center}
For example, complementing the second state preserves it. Applying
AND to two literals is covered by $(2,856,587,875,4)$, and XOR by
$(2,571,571,426,8)$. The search for a suitable state need not be
deterministic. It suffices that some row
dominate each candidate triple with matching density and size.
\end{document}